\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\N}{\mathbb{N}}
\newcommand{\shift}{\operatorname{shift}}
\newcommand{\shiftZ}{\operatorname{shiftZ}}
\newcommand{\eval}{\operatorname{eval}}
\newcommand{\fibK}{F_k}

\title{Canonical Generalized Zeckendorf Representations and Exact Shift Inequalities\\
for $k$-Step Linear Recurrences}
\author{Jaden Wong\thanks{AI-assisted formalization and exposition; all theorems independently verified in Lean~4.37.1.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
For every integer $k \ge 2$, define the $k$-step linear recurrence sequence (\emph{$k$-bonacci sequence}) $(\fibK(n))_{n \ge 0}$ by $\fibK(n) = 2^n$ for $0 \le n < k$ and $\fibK(n + k) = \sum_{j=0}^{k-1} \fibK(n + j)$ for all $n \ge 0$. A finite strictly descending list of indices $R = [i_1, i_2, \dots, i_m] \subseteq \N$ is a \emph{valid $k$-Zeckendorf representation} if it contains no $k$ consecutive integers, with value $\eval_k(R) = \sum_{r=1}^{m} \fibK(i_r)$. We present a complete, self-contained, and Lean~4 machine-verified proof of the generalized Zeckendorf theorem: every $n \in \N$ admits a unique valid $k$-Zeckendorf representation $Z_k(n)$, produced constructively by a linear-depth greedy algorithm. The proof centers on a sharp difference recurrence $\fibK(n + 1) + \fibK(n - k) = 2\fibK(n)$ (for $n \ge k$), the doubling bound $\fibK(n + 1) \le 2\fibK(n)$, and a telescoping upper-bound lemma showing that every valid $k$-Zeckendorf representation supported strictly below index $n$ has value strictly less than $\fibK(n)$. Specializing to $k = 2$ recovers the classical Fibonacci Zeckendorf theorem ($\fibK(n) = F_{n+2}$) and yields an exact structural theory of representation shifts: defining the index-shift operator $\shift_m(R) = [i + m : i \in R]$, we establish the general $k$-bonacci shift recurrence $\eval_k(\shift_k(R)) = \sum_{j=0}^{k-1} \eval_k(\shift_j(R))$ and prove via carry-preserving insertion that the canonical Fibonacci $1$-shift function $\shiftZ(n) = \eval_2(\shift_1(Z_2(n)))$ obeys the exact step identity
\[
  \shiftZ(n + 1) = \shiftZ(n) + \begin{cases} 1 & \text{if } 0 \in Z_2(n), \\ 2 & \text{if } 0 \notin Z_2(n). \end{cases}
\]
This immediately yields strict monotonicity of $\shiftZ$, exact unit-step gap bounds $\shiftZ(n + 1) - \shiftZ(n) \in \{1, 2\}$, and global bounds $n \le \shiftZ(n) \le 2n$ for all $n \in \N$. Every definition and theorem is formally verified from first principles in Lean~4.37.1 with zero \texttt{sorry}, zero \texttt{admit}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

Zeckendorf's theorem \cite{Zeckendorf1972} (also established earlier by Lekkerkerker \cite{Lekkerkerker1952}) states that every nonnegative integer can be written uniquely as a sum of distinct, non-consecutive Fibonacci numbers $F_2 = 1, F_3 = 2, F_4 = 3, F_5 = 5, \dots$. This canonical representation underpins a rich theory of complete sequences, Ostrowski numeration, automatic sequences, and combinatorial games.

More generally, Fraenkel \cite{Fraenkel1985} studied numeration systems arising from general linear recurrences, in particular the $k$-step \emph{$k$-bonacci} sequences (with $k = 2$ corresponding to Fibonacci, $k = 3$ to Tribonacci, $k = 4$ to Tetranacci, and so forth). For each $k \ge 2$, prohibiting $k$ consecutive terms yields a canonical representation for every $n \in \N$ via the greedy algorithm.

In this paper, we give a completely self-contained, elementary, and machine-checked development of:
\begin{enumerate}[leftmargin=1.8em]
  \item the basic analytic and algebraic identities of the generalized $k$-bonacci sequence $\fibK(n)$ (Section~\ref{sec:fibk});
  \item valid $k$-Zeckendorf representations and the key telescoping upper-bound lemma (Section~\ref{sec:telescoping});
  \item constructive existence via the greedy algorithm and uniqueness, yielding the generalized Zeckendorf theorem and its classical Fibonacci specialization (Section~\ref{sec:zeckendorf});
  \item exact shift recurrences for all $k \ge 2$ and the exact unit-step characterization, monotonicity, and gap bounds for the Fibonacci $1$-shift map $\shiftZ(n)$ (Section~\ref{sec:shifts});
  \item worked numerical examples verified directly in Lean~4.37.1 and a complete mapping between paper theorems and formal declarations (Sections~\ref{sec:examples} and~\ref{sec:formal}).
\end{enumerate}

The entire formalization consists of a single self-contained Lean~4.37.1 module \texttt{Paper05.lean} in namespace \texttt{HexagonPapers.Paper05}, with no Mathlib or external library dependencies, built cleanly via \texttt{lake build} inside the ancillary directory \texttt{anc/}.

\section{The Generalized $k$-Bonacci Sequence}\label{sec:fibk}

\begin{definition}[$k$-bonacci sequence]
For integers $k \ge 1$ and $n \ge 0$, define $\fibK(n) \in \N$ by
\[
  \fibK(n) =
  \begin{cases}
    2^n & \text{if } 0 \le n < k, \\
    \displaystyle\sum_{j=0}^{k-1} \fibK(n - k + j) & \text{if } n \ge k.
  \end{cases}
\]
Equivalently, $\fibK(n + k) = \sum_{j=0}^{k-1} \fibK(n + j)$ for all $n \in \N$.
\end{definition}

In our Lean formalization, $\fibK$ is computed via a reverse prefix list \texttt{fibKSeq k n} $= [\fibK(n-1), \dots, \fibK(0)]$, which runs in $O(nk)$ time and avoids dependent termination proofs while immediately yielding the recurrence equations \texttt{fibK\_lt}, \texttt{fibK\_rec}, and \texttt{fibK\_add\_k}.

\begin{lemma}[Difference recurrence and doubling bound]\label{lem:diff}
Let $k \ge 1$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item For every $n \ge k$,
  \[
    \fibK(n + 1) + \fibK(n - k) = 2\fibK(n).
  \]
  \item At the boundary $n = k$, $\fibK(k) + 1 = 2\fibK(k - 1)$.
  \item For every $n \in \N$, $\fibK(n + 1) \le 2\fibK(n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), expand the window sum $W = \sum_{j=0}^{k} \fibK(n - k + j)$ in two ways: splitting off the left endpoint yields $W = \fibK(n - k) + \fibK(n + 1)$, while splitting off the right endpoint yields $W = \fibK(n) + \fibK(n) = 2\fibK(n)$.
For (ii), $\fibK(k) + 1 = \sum_{j=0}^{k-1} 2^j + 1 = 2^k = 2 \cdot 2^{k-1} = 2\fibK(k - 1)$.
Part (iii) follows immediately from (i), (ii), and the exact doubling $\fibK(n + 1) = 2\fibK(n)$ for $n + 1 < k$.
\end{proof}

\begin{proposition}[Positivity, strict monotonicity, and classical Fibonacci bridge]\label{prop:mono}
Let $k \ge 2$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $\fibK(n) > 0$ for all $n \in \N$.
  \item $\fibK(n) < \fibK(n + 1)$ for all $n \in \N$. Hence $\fibK$ is strictly increasing and injective.
  \item $n + 1 \le \fibK(n)$ for all $n \in \N$.
  \item For $k = 2$, $F_2(n) = F_{n+2}$ for all $n \in \N$, where $(F_n)$ is the standard Fibonacci sequence $F_0 = 0, F_1 = 1, F_{n+2} = F_{n+1} + F_n$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (i) follows by strong induction on $n$ since $2^n > 0$ and a nonempty sum of positive integers is positive. For (ii), if $n + 1 < k$ then $2^n < 2^{n+1}$; if $n + 1 = k$ then $\fibK(k) = 2\fibK(k-1) - 1 > \fibK(k-1)$ because $k \ge 2$ gives $\fibK(k-1) = 2^{k-1} \ge 2$; and if $n \ge k$ then $\fibK(n)$ is a sum of $k \ge 2$ positive terms including $\fibK(n - k)$, so $\fibK(n - k) < \fibK(n)$ and Lemma~\ref{lem:diff}(i) gives $\fibK(n) < \fibK(n + 1)$. Part (iii) follows by induction from $\fibK(0) = 1$ and (ii). Part (iv) follows by strong induction from $F_2(0) = 1 = F_2$, $F_2(1) = 2 = F_3$, and the identical recurrence.
\end{proof}

\section{Valid Representations and the Telescoping Upper Bound}\label{sec:telescoping}

\begin{definition}[Valid $k$-Zeckendorf representation]
A list of indices $R = [i_1, i_2, \dots, i_m]$ of natural numbers is a \emph{valid $k$-Zeckendorf representation} (written \texttt{IsZeckendorfK k R}) if:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item $R$ is strictly descending: $i_1 > i_2 > \dots > i_m$;
  \item $R$ contains no $k$ consecutive integers: there is no index $t$ such that $i_{t+j} = i_t - j$ for all $0 \le j < k$.
\end{enumerate}
Its \emph{value} is $\eval_k(R) = \sum_{r=1}^{m} \fibK(i_r)$ (with $\eval_k([]) = 0$). We say $R$ is \emph{supported strictly below $n$} (written \texttt{ValidZeckK k n R}) if $R$ is valid and $i < n$ for all $i \in R$.
\end{definition}

For completeness, the Lean module also defines boolean digit-vector evaluators \texttt{evalBoolRep} and the no-$k$-consecutive-ones predicate \texttt{noKConsecOnes}, alongside the conversion \texttt{toBoolVec}.

\begin{lemma}[Key telescoping upper bound]\label{lem:telescoping}
Let $k \ge 2$ and $n \in \N$. Every valid $k$-Zeckendorf representation $R$ supported strictly below $n$ satisfies
\[
  \eval_k(R) < \fibK(n).
\]
\end{lemma}

\begin{proof}
We proceed by strong induction on $n$.
\begin{itemize}[leftmargin=1.5em]
  \item If $n < k$, then since $R$ is strictly descending with all entries in $\{0, \dots, n - 1\}$,
  \[
    \eval_k(R) \le \sum_{i=0}^{n-1} 2^i = 2^n - 1 < 2^n = \fibK(n).
  \]
  \item If $n \ge k$ and $R = []$, then $\eval_k(R) = 0 < \fibK(n)$ by Proposition~\ref{prop:mono}(i).
  \item If $n \ge k$ and $R = a :: R'$ with $a + 1 < n$, then $R$ is supported strictly below $a + 1$, so by the induction hypothesis and strict monotonicity,
  \[
    \eval_k(R) < \fibK(a + 1) < \fibK(n).
  \]
  \item If $n \ge k$ and $R = (n - 1) :: R'$, peel off the maximal contiguous descending prefix $n - 1, n - 2, \dots, n - r$ at the front of $R$. Because $R$ contains no $k$ consecutive integers, we have $1 \le r \le k - 1$. The remaining tail $T$ is a valid $k$-Zeckendorf representation whose entries are all strictly below $n - (r + 1)$ (since $n - r - 1$ is absent). Notice that $r + 1 \le k \le n$, so $n - (r + 1) < n$. By the induction hypothesis, $\eval_k(T) < \fibK(n - (r + 1))$. Therefore,
  \begin{align*}
    \eval_k(R)
      &= \sum_{j=1}^{r} \fibK(n - j) + \eval_k(T) \\
      &< \sum_{j=1}^{r} \fibK(n - j) + \fibK(n - (r + 1)) \\
      &= \sum_{j=0}^{r} \fibK(n - (r + 1) + j)
      \le \sum_{j=0}^{k-1} \fibK(n - k + j)
      = \fibK(n),
  \end{align*}
  where the second inequality holds because the window of length $r + 1$ ending at $n - 1$ is a suffix of the window of length $k$ ending at $n - 1$. \qedhere
\end{itemize}
\end{proof}

\section{Existence, Uniqueness, and the Greedy Algorithm}\label{sec:zeckendorf}

Define the bounded greedy algorithm \texttt{greedyAux k b rem} by structural recursion on the upper bound $b$: $\texttt{greedyAux } k\; 0\; \mathit{rem} = []$, and
\[
  \texttt{greedyAux } k\; (b + 1)\; \mathit{rem} =
  \begin{cases}
    b :: \texttt{greedyAux } k\; b\; (\mathit{rem} - \fibK(b)) & \text{if } \fibK(b) \le \mathit{rem}, \\
    \texttt{greedyAux } k\; b\; \mathit{rem} & \text{otherwise.}
  \end{cases}
\]
Set $Z_k(n) = \texttt{greedyRep } k\; n = \texttt{greedyAux } k\; n\; n$.

\begin{theorem}[Canonical generalized Zeckendorf theorem]\label{thm:zeckendorf}
For every $k \ge 2$ and every $n \in \N$, there exists a unique valid $k$-Zeckendorf representation $R$ such that $\eval_k(R) = n$. Moreover, this unique representation is given by the greedy output $R = Z_k(n)$.
\end{theorem}

\begin{proof}
\emph{Existence.} By Proposition~\ref{prop:mono}(iii), $n < n + 1 \le \fibK(n)$. We show that whenever $\mathit{rem} < \fibK(b)$, the list $R = \texttt{greedyAux } k\; b\; \mathit{rem}$ is supported strictly below $b$, is strictly descending, satisfies $\eval_k(R) = \mathit{rem}$, and contains no $k$ consecutive integers.
\begin{itemize}[leftmargin=1.5em]
  \item Evaluation follows by induction on $b$: if $\fibK(b) \le \mathit{rem} < \fibK(b + 1)$, Lemma~\ref{lem:diff}(iii) implies $\mathit{rem} - \fibK(b) < \fibK(b)$, so the recursive call evaluates to $\mathit{rem} - \fibK(b)$.
  \item Support below $b$ and strict descent follow immediately by induction on $b$.
  \item To rule out $k$ consecutive elements, maintain the invariant that if the active descending run has length $\mathit{run} < k$ ending at $\mathit{prev} = b$, then for every $r$ with $\mathit{run} + r = k$ and $r \le b$ we have $\mathit{rem} < \sum_{j=0}^{r-1} \fibK(b - r + j)$. Whenever a new run starts by selecting $b$ with $\mathit{rem} < \fibK(b + 1)$, this invariant holds because $\sum_{j=0}^{k-2} \fibK(b - (k-1) + j) + \fibK(b) = \fibK(b + 1)$. Whenever an active run extends by selecting $b$, the bound for $r = 1$ reads $\mathit{rem} < \fibK(b)$ if $\mathit{run} + 1 = k$, contradicting $\fibK(b) \le \mathit{rem}$; thus $\mathit{run} + 1 < k$.
\end{itemize}

\emph{Uniqueness.} Suppose $R_1$ and $R_2$ are valid $k$-Zeckendorf representations with $\eval_k(R_1) = \eval_k(R_2)$. We induct on $R_1$. If either list is empty, positivity (Proposition~\ref{prop:mono}(i)) forces the other to be empty. Otherwise write $R_1 = a :: T_1$ and $R_2 = b :: T_2$. If $a < b$, then $R_1$ is supported strictly below $b$, so Lemma~\ref{lem:telescoping} yields
\[
  \eval_k(R_1) < \fibK(b) \le \fibK(b) + \eval_k(T_2) = \eval_k(R_2),
\]
a contradiction. By symmetry, $b < a$ is impossible. Hence $a = b$; canceling $\fibK(a)$ gives $\eval_k(T_1) = \eval_k(T_2)$, and the induction hypothesis gives $T_1 = T_2$.
\end{proof}

\begin{corollary}[Classical Fibonacci Zeckendorf theorem]
For every $n \in \N$, there exists a unique strictly descending list $R$ of indices with no two consecutive entries such that $\sum_{i \in R} F_{i+2} = n$.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:zeckendorf} at $k = 2$ and Proposition~\ref{prop:mono}(iv).
\end{proof}

\section{Exact Shift Recurrences and Fibonacci Shift Inequalities}\label{sec:shifts}

For any integer $m \ge 0$ and index list $R$, define the upward index shift $\shift_m(R) = [i + m : i \in R]$. Because adding $m$ preserves both strict ordering and differences between elements, $\shift_m$ preserves validity for all $k \ge 2$ (\texttt{shiftUp\_valid}).

\begin{proposition}[Exact $k$-bonacci shift recurrence]\label{prop:shiftk}
For every $k \in \N$ and every index list $R$,
\[
  \eval_k(\shift_k(R)) = \sum_{j=0}^{k-1} \eval_k(\shift_j(R)).
\]
In particular, for $k = 2$, $\eval_2(\shift_2(R)) = \eval_2(\shift_1(R)) + \eval_2(R)$.
\end{proposition}

\begin{proof}
By linearity over $R$, each index $a \in R$ contributes $\fibK(a + k) = \sum_{j=0}^{k-1} \fibK(a + j)$.
\end{proof}

Now specialize to $k = 2$ and define the canonical Fibonacci $1$-shift function
\[
  \shiftZ(n) = \eval_2(\shift_1(Z_2(n))).
\]
Note that adjacent elements $(a, b)$ of any valid $2$-Zeckendorf representation satisfy the exact gap bound $b + 2 \le a$ (\texttt{isZeckendorf2\_gap}).

\begin{lemma}[Simultaneous carry-preserving insertion]\label{lem:carry}
Let $R$ be a valid $2$-Zeckendorf representation whose elements all satisfy $x \ge i + 1$. Then there exists a valid $2$-Zeckendorf representation $R'$ with all elements $\ge i$ such that
\[
  \eval_2(R') = \eval_2(R) + F_2(i)
  \qquad\text{and}\qquad
  \eval_2(\shift_1(R')) = \eval_2(\shift_1(R)) + F_2(i + 1).
\]
\end{lemma}

\begin{proof}
Induct on $R$ from the right (its smallest element). If $R = []$, take $R' = [i]$. Otherwise write $R = I \mathbin{+\!\!+} [a]$, where every $x \in I$ satisfies $x \ge a + 2$.
\begin{itemize}[leftmargin=1.5em]
  \item If $a \ge i + 2$, take $R' = I \mathbin{+\!\!+} [a, i]$. Both equations hold directly.
  \item If $a = i + 1$, every $x \in I$ satisfies $x \ge i + 3 = (i + 2) + 1$. Apply the induction hypothesis to insert $i + 2$ into $I$, obtaining $R'$. Because $F_2(i + 2) = F_2(i) + F_2(i + 1)$ and $F_2(i + 3) = F_2(i + 1) + F_2(i + 2)$, both the unshifted and $1$-shifted sums are preserved identically by the carry $\{i + 1, i\} \mapsto \{i + 2\}$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Exact Fibonacci Zeckendorf $1$-shift step identity]\label{thm:shiftz}
For every $n \in \N$,
\[
  \shiftZ(n + 1) = \shiftZ(n) +
  \begin{cases}
    1 & \text{if } 0 \in Z_2(n), \\
    2 & \text{if } 0 \notin Z_2(n).
  \end{cases}
\]
\end{theorem}

\begin{proof}
Let $R = Z_2(n)$, so $\eval_2(R) = n$.
\begin{itemize}[leftmargin=1.5em]
  \item If $0 \notin R$, every element of $R$ is $\ge 1$. Lemma~\ref{lem:carry} at $i = 0$ produces a valid representation $R'$ with $\eval_2(R') = n + F_2(0) = n + 1$ and $\eval_2(\shift_1(R')) = \shiftZ(n) + F_2(1) = \shiftZ(n) + 2$. By uniqueness (Theorem~\ref{thm:zeckendorf}), $R' = Z_2(n + 1)$.
  \item If $0 \in R$, since $R$ is strictly descending and valid, $R = I \mathbin{+\!\!+} [0]$ with every $x \in I$ satisfying $x \ge 2$. Lemma~\ref{lem:carry} at $i = 1$ inserts $1$ into $I$, producing a valid $R'$ with
  \[
    \eval_2(R') = \eval_2(I) + F_2(1) = (\eval_2(I) + 1) + 1 = n + 1
  \]
  and
  \[
    \eval_2(\shift_1(R')) = \eval_2(\shift_1(I)) + F_2(2) = (\eval_2(\shift_1(I)) + 2) + 1 = \shiftZ(n) + 1.
  \]
  By uniqueness, $R' = Z_2(n + 1)$. \qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Gap bounds, strict monotonicity, and global bounds]\label{cor:shiftbounds}
For all $m, n \in \N$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $\shiftZ(n) + 1 \le \shiftZ(n + 1) \le \shiftZ(n) + 2$ (exact gap set $\{1, 2\}$);
  \item if $m < n$, then $\shiftZ(m) < \shiftZ(n)$;
  \item $n \le \shiftZ(n) \le 2n$.
\end{enumerate}
\end{corollary}

\section{Worked Examples Verified in Lean~4}\label{sec:examples}

All numerical values below were evaluated directly inside Lean~4.37.1 using \texttt{\#eval} and (for $n = 100$) also proved in the kernel via \texttt{greedyRep\_eq\_of\_valid} and \texttt{decide}.

\begin{table}[ht]
\centering
\caption{First ten terms of the $k$-bonacci sequence $\fibK(n)$ for $k = 2, 3, 4$.}
\label{tab:fibk}
\begin{tabular}{@{}crrrrrrrrrr@{}}
\toprule
$k \backslash n$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ \\
\midrule
$k = 2$ (Fibonacci)   & $1$ & $2$ & $3$ & $5$ & $8$  & $13$ & $21$ & $34$  & $55$  & $89$  \\
$k = 3$ (Tribonacci)  & $1$ & $2$ & $4$ & $7$ & $13$ & $24$ & $44$ & $81$  & $149$ & $274$ \\
$k = 4$ (Tetranacci)  & $1$ & $2$ & $4$ & $8$ & $15$ & $29$ & $56$ & $108$ & $208$ & $401$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Canonical $k$-Zeckendorf representations for $n = 42$ and $n = 100$.}
\label{tab:decomp}
\small
\begin{tabular}{@{}rlll@{}}
\toprule
$n$ & $Z_2(n)$ & $Z_3(n)$ & $Z_4(n)$ \\
\midrule
$42$  & $[7, 4]$ ($34{+}8$), $\shiftZ = 68$ & $[5, 4, 2, 0]$ ($24{+}13{+}4{+}1$) & $[5, 3, 2, 0]$ ($29{+}8{+}4{+}1$) \\
$100$ & $[9, 4, 2]$ ($89{+}8{+}3$), $\shiftZ = 162$ & $[7, 4, 2, 1]$ ($81{+}13{+}4{+}2$) & $[6, 5, 4]$ ($56{+}29{+}15$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Fibonacci $1$-shift values $\shiftZ(n)$ and exact step increment $\Delta(n) = \shiftZ(n+1) - \shiftZ(n)$ for $0 \le n \le 15$.}
\label{tab:shifts}
\begin{tabular}{@{}rrcr@{\hspace{2.5em}}rrcr@{}}
\toprule
$n$ & $Z_2(n)$ & $\shiftZ(n)$ & $\Delta(n)$ & $n$ & $Z_2(n)$ & $\shiftZ(n)$ & $\Delta(n)$ \\
\midrule
$0$ & $[]$         & $0$  & $2$ & $8$  & $[4]$       & $13$ & $2$ \\
$1$ & $[0]$        & $2$  & $1$ & $9$  & $[4, 0]$    & $15$ & $1$ \\
$2$ & $[1]$        & $3$  & $2$ & $10$ & $[4, 1]$    & $16$ & $2$ \\
$3$ & $[2]$        & $5$  & $2$ & $11$ & $[4, 2]$    & $18$ & $2$ \\
$4$ & $[2, 0]$     & $7$  & $1$ & $12$ & $[4, 2, 0]$ & $20$ & $1$ \\
$5$ & $[3]$        & $8$  & $2$ & $13$ & $[5]$       & $21$ & $2$ \\
$6$ & $[3, 0]$     & $10$ & $1$ & $14$ & $[5, 0]$    & $23$ & $1$ \\
$7$ & $[3, 1]$     & $11$ & $2$ & $15$ & $[5, 1]$    & $24$ & $2$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}\label{sec:formal}

The standalone Lean~4.37.1 package in \texttt{anc/} contains \texttt{Paper05.lean}, \texttt{lakefile.toml}, \texttt{lean-toolchain} (\texttt{leanprover/lean4:v4.37.1}), and \texttt{LICENSE}. It builds with \texttt{lake build} using zero external imports, zero \texttt{sorry}, zero \texttt{admit}, and zero custom axioms. Table~\ref{tab:formal} maps each paper result to its verified Lean declaration; running \texttt{\#print axioms} confirms that every theorem depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[ht]
\centering
\caption{Correspondence between paper results and verified Lean~4.37.1 declarations in \texttt{HexagonPapers.Paper05}.}
\label{tab:formal}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Paper Result & Lean Declaration \\
\midrule
Recurrence $\fibK(n + k) = \sum_{j=0}^{k-1} \fibK(n + j)$ & \texttt{fibK\_add\_k}, \texttt{fibK\_rec} \\
Lemma~\ref{lem:diff} (difference \& doubling) & \texttt{fibK\_step\_add}, \texttt{fibK\_k\_step}, \\
 & \texttt{fibK\_succ\_le\_two\_mul} \\
Proposition~\ref{prop:mono} (positivity, mono., $F_{n+2}$) & \texttt{fibK\_pos}, \texttt{fibK\_strictMono}, \\
 & \texttt{fibK\_injective}, \texttt{fibK\_two\_eq\_fib} \\
Lemma~\ref{lem:telescoping} (telescoping upper bound) & \texttt{evalRep\_lt\_fibK} \\
Theorem~\ref{thm:zeckendorf} (existence \& uniqueness) & \texttt{zeckendorfK\_exists}, \texttt{zeckendorfK\_unique}, \\
 & \texttt{zeckendorfK\_exists\_unique} \\
Classical Fibonacci corollary & \texttt{zeckendorf\_fib\_exists\_unique} \\
Proposition~\ref{prop:shiftk} (shift recurrence) & \texttt{evalRep\_shiftUp\_k}, \texttt{evalRep\_shiftUp\_two} \\
Adjacent gap bound ($b + 2 \le a$) & \texttt{isZeckendorf2\_gap} \\
Theorem~\ref{thm:shiftz} (exact $1$-shift identity) & \texttt{shiftZ\_succ} \\
Corollary~\ref{cor:shiftbounds} (gaps, mono., bounds) & \texttt{shiftZ\_gap\_bounds}, \texttt{shiftZ\_strictMono}, \\
 & \texttt{shiftZ\_global\_bounds} \\
Worked examples ($n = 100$) & \texttt{ex\_zeck2\_100}, \texttt{ex\_shiftZ\_100}, \\
 & \texttt{ex\_zeck3\_100}, \texttt{ex\_zeck4\_100} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}